\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.44in,textheight=9.36in,top=.80in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs,mathtools}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Binary digits of divisor counts and Lambert sums},
 pdfsubject={Binary runs and prime divisors of a uniform integer}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf1}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\supp}{supp}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Binary digits of divisor counts and Lambert sums\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\newcommand{\wt}{s_2}
\newcommand{\run}{r_2}
\newcommand{\low}{\omega_{\le U}}
\newcommand{\circleabs}[1]{\left\|#1\right\|}

\begin{abstract}
Choose an integer \(n\) uniformly in \((X,2X]\). Count its
divisors up to a prescribed cutoff \(1\le B\le X\) and write
the count in binary. Set aside a longest run of consecutive
ones. We prove that the expected number of ones left is
bounded independently of \(X\) and \(B\). The run length and
the original number of ones both differ from the number of
distinct prime factors of \(n\) above \(X/B\) by errors with
uniformly exponential tails.

The same divisor counts arise when adding terms \(1/(2^i-1)\)
in binary. Before carrying, the geometric series for each
term contributes a one at positions \(i,2i,3i,\ldots\) after
the binary point. A block of exponents \(d,2d,\ldots,md\)
therefore contributes at position \(dn\) once for each
divisor of \(n\) up to \(m\).

Take infinitely many disjoint finite blocks of exponents.
We prove that if the reciprocals of their steps \(d\) are
summable, the sum of \(1/(2^i-1)\) over all those exponents is
irrational and nonnormal in base two, however long the blocks.
Every binary word that occurs has positive logarithmic frequency. We extend these conclusions to
overlapping blocks with signed integer weights under a
summability condition on their bit lengths, provided
infinitely many coefficients survive cancellation.
\end{abstract}

\section{Removing one divisor}

The number \(120=2^3\cdot3\cdot5\) has sixteen divisors. Count
all of them and the answer in binary is \((10000)_2\). Omit just
\(120\) itself and the answer is \((1111)_2\). How often does removing
the largest divisors fill a long string of zeros with ones?

For a squarefree integer with \(k\) prime factors the full
count is \(2^k\). Each new prime doubles the count, moving its
single one a place to the left. How far does the borrow travel
when we stop counting at a cutoff \(B\)? Consider
\(210=2\cdot3\cdot5\cdot7\) and \(B=75\). The omitted divisors
are \(105\) and \(210\), paired with the divisors \(2\) and
\(1\) below \(210/75\). In binary we subtract
\[
                 (10000)_2-(10)_2=(1110)_2 .
\]
Of the four primes dividing \(210\), only \(2\) is below
\(210/75\). Subtracting \(2^1\) from \(2^4\) leaves three
consecutive ones. Exactly three prime factors of \(210\)
exceed \(210/75\), namely \(3,5,7\). Is this a coincidence?

In general, pairing each omitted divisor \(d>B\) with
\(n/d<n/B\) gives
\[
 D_B(n)=\#\{d:d\mid n,\ d\le B\}
       =\tau(n)-\#\{d:d\mid n,\ d<n/B\},
\]
where \(\tau(n)\) counts all divisors. Choose \(n\) uniformly
from the integers in \((X,2X]\), with \(X\ge2\), and fix
\(1\le B\le X\). The complementary cutoff \(n/B\) lies
between \(X/B\) and \(2X/B\).

Number binary places from zero at the right. For \(B>\sqrt X\)
we shall see that the ones of the two counts on the right
typically lie in two short ranges. The ones of \(\tau(n)\)
cluster near the place given by the number of distinct prime
factors of \(n\). Those of the omitted count cluster near
the place given by the number of these primes up to \(X/B\).
When the ranges are disjoint, borrowing fills the intervening
places with ones. This suggests
predicting the run length by the difference
\[
           J_B(n)=\#\{p:p\text{ prime},\ p\mid n,\ p>X/B\}.
\]
For smaller \(B\), both this prediction and the actual run
length are usually small. Let \(\wt(v)\) count the ones in the binary expansion of a
positive integer \(v\), and let \(\run(v)\) be the length of
its longest run of ones.

\begin{theorem}\label{digits}
There are absolute \(C,c>0\) such that for every \(1\le B\le X\)
and \(h\ge0\),
\[
 \Prob\!\left(\max\left\{
   |\wt(D_B(n))-J_B(n)|,\ |\run(D_B(n))-J_B(n)|
                         \right\}>h\right)\le C e^{-ch}.
\]
\end{theorem}

Here \(C,c\) work for every cutoff chosen before the draw. We do
not take a maximum over cutoffs after observing \(n\).
In particular the expected number of ones outside a longest run is
bounded uniformly. The run itself can be long. Put
\(\mu_B=\sum_{X/B<p\le2X}1/p\), and take natural logarithms throughout.

\begin{corollary}\label{normal}
For either statistic \(Y=\wt(D_B(n))\) or \(\run(D_B(n))\),
\[
   \E Y=\mu_B+O(1)
       =\log\frac{\log(2X)}{\log(2X/B)}+O(1).
\]
Whenever \(\mu_B\to\infty\), the variable
\((Y-\mu_B)/\sqrt{\mu_B}\) converges in distribution to a
standard normal random variable.
\end{corollary}

For instance the following expected values are accurate up to a
bounded additive error, with \(\epsilon,\delta\) fixed in \((0,1)\).
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Cutoff & Expected number of ones\\ \midrule
\(X^{1-\epsilon}\) & \(\log(1/\epsilon)+O(1)\)\\
\(X/\exp((\log X)^\delta)\) & \((1-\delta)\log\log X+O(1)\)\\
\(X\) & \(\log\log X+O(1)\)\\
\bottomrule
\end{tabular}
\end{center}
The first row gives a bounded expectation for every fixed
\(\epsilon>0\), however small. In the last row we omit only
\(n\) itself, since all its proper divisors are at most
\(n/2\le X\). The expected run length now grows like
\(\log\log X\).

\subsection{Why the binary digits matter for Lambert sums}

Which infinite selections from \(1,1/3,1/7,1/15,\ldots\)
have irrational sum? A rational number has eventually periodic
binary digits. To see where divisor counts enter this question,
expand each selected reciprocal as a geometric series,
\[
                \frac1{2^i-1}=2^{-i}+2^{-2i}+2^{-3i}+\cdots .
\]
Imagine writing these series one below another and adding
in binary. The term with exponent \(i\) contributes a one
in column \(m\), the column for \(2^{-m}\), exactly when
\(i\mid m\). For instance, take exponents \(2,4,6,8\).
All four divide \(24\), so column \(24\) contributes
\(4\cdot 2^{-24}=2^{-22}\). Move the binary point \(21\)
places to the right and this column contributes a half. Move
it one place farther and the contribution is an integer,
invisible in the fractional part. Even a huge count can disappear
this way. Its binary digits tell us when.

A whole block of exponents \(d,2d,\ldots,Bd\) contributes
to column \(m\) only when \(d\mid m\). In that case we count
the indices \(k\le B\) with \(k\mid m/d\), precisely
\(D_B(m/d)\). For the example above, this is \(D_4(12)=4\),
one for each of \(1,2,3,4\). Estimating each exponent separately would make
our estimate of the block's influence on the fractional part
grow with \(B\). By tracking the bits of this single count we
can bound the average effect independently of the block length.

After a shift of \(n\) places the new fractional part starts
with digit \(n+1\) of the original expansion. We use the
terminating expansion whenever possible. For a given word,
sum \(1/n\) over \(1\le n\le X\) for which the word begins
at position \(n+1\), then divide by \(H_X=\sum_{n\le X}1/n\). The limit, when it
exists, is the word's \emph{logarithmic frequency}.
Section~\ref{transfer} explains how these weights let us
handle blocks whose periods far exceed \(X\).

Consider first disjoint blocks and give each exponent weight
one. Column \(m\) can receive a contribution from a block of
step \(d\) only at multiples of \(d\), a fraction \(1/d\)
of all columns. If there are infinitely many blocks and the
sum of these fractions is finite, we prove that the resulting
Lambert sum is irrational. There is no upper bound on how
many multiples we may take in a block.

We also show that the sum is nonnormal. Normality in base
two requires each word of length \(l\) to occur with ordinary
limiting frequency \(2^{-l}\) for every \(l\ge1\). The full
result allows integer weights on blocks, adding them wherever
blocks overlap.

\newpage
\begin{theorem}\label{blocks}
For each block \(d_b,2d_b,\ldots,B_b d_b\) with \(d_b,B_b\)
positive integers, assign a nonzero integer weight \(c_b\).
Let \(K_b=1+\lfloor\log_2 |c_b|\rfloor\) count the binary digits
of its magnitude. Suppose that for some fixed \(A>3\),
\begin{equation}\label{cost}
       \mathcal C=\sum_b\frac{K_b^A}{d_b}<\infty,\qquad
       a_i=\sum_b c_b\,\ind_{d_b\mid i,\ i\le B_b d_b}.
\end{equation}
If infinitely many \(a_i\) are nonzero, the number
\[
                          \xi=\sum_{i\ge1}\frac{a_i}{2^i-1}
\]
is irrational and nonnormal in base two. The probability measures
\[
              \frac1{H_X}\sum_{1\le n\le X}\frac1n
                                      \,\delta_{\{2^n\xi\}}
\]
on the circle converge weakly to a singular continuous law with
support equal to the closure of the doubling orbit of \(\xi\).
Every binary word has a logarithmic frequency, positive whenever
the word occurs.
\end{theorem}

Here \(\{2^n\xi\}\) is the fractional part after shifting \(n\)
places, and \(\delta_x\) is a unit mass at \(x\). The orbit
starts with \(\xi\bmod1\). The limit has no atoms and is
carried by a set of length zero. The last assertion includes
a word seen just once in a finite prefix. If it occurs at all, it
must keep returning.

Blocks may overlap. Subtracting an initial segment lets us begin
a block at any multiple. For unit weights the condition is simply
\(\sum_b1/d_b<\infty\). More generally it follows from
\(\sum_b |c_b|^\alpha/d_b<\infty\) for \emph{any} fixed \(\alpha>0\).
For example take singleton blocks at \(d_b=2^b\) with
\(c_b=2^{\lfloor 2^{b/4}\rfloor}\). Theorem~\ref{blocks} applies
with \(3<A<4\), although no positive power of these weights is
summable against \(1/d_b\).

The condition on the surviving coefficients matters. For example, for each \(d=1,2,4,8,\ldots\) take
two singleton blocks at \(d\) of weights \(1\) and \(-1\).
The cost is finite and the sum is zero.

At most \(\mathcal C v\) blocks have step at most \(v\), and
each has \(K_b\le(\mathcal C v)^{1/A}\). Thus all coefficients
are well defined and \(\log(2+|a_v|)\ll v^{1/A}\), giving absolute
convergence.

For singleton blocks of weight one, the irrationality conclusion recovers the summable-support case of Ringer
\cite[Theorem~9.6]{ringer} and \cite{mass}. Ringer's more general
condition asks for a positive fractional moment of the number of
large selected divisors to tend uniformly to zero for a selection.
Under \(\sum_i |a_i|/i<\infty\), our earlier
\cite[Theorem~3]{freq} gives the orbit and word conclusions with
ordinary frequencies. Theorem~\ref{blocks} uses logarithmic
frequencies for the larger class of finite blocks. We do not
assert ordinary convergence in this generality. The following
example shows how much freedom the block condition permits.

\subsection{Many selected divisors at little cost}

Take an increasing sequence of odd primes \(p_r\) with
\(\sum_r 1/p_r<\infty\). At stage \(r\), start beyond all indices
used so far and take consecutive multiples of \(p_r\) through a
sufficiently large finite endpoint. The cost in \eqref{cost} is
at most \(2/p_r\), since we may subtract an initial segment.

The block contributes only to columns divisible by \(p_r\).
Its length, however, is entirely at our disposal. We can make
its contribution in many of those columns so large that even
the fractional moment bound in Ringer fails.

More precisely, among the integers
divisible by \(p_r\), at least half in natural density have
at least \(2^{p_r}\) divisors in this block. Indeed make the block
long enough that the primes \(q\ne p_r\) with \(p_rq\) in the block
have sum of reciprocals above \(4\cdot2^{p_r}\). This is possible
by divergence of the prime reciprocal sum. Conditional on divisibility
by \(p_r\), the tests \(q\mid n\) in this finite list are independent
in natural density by the Chinese remainder theorem. Their count has
variance at most its mean, so Chebyshev gives the stated proportion.
For any \(\alpha>0\), this block alone contributes at least
\(2^{\alpha p_r}/(2p_r)\) to the limiting lower bound for the mean
\(\alpha\)-th power of the number of selected divisors beyond any
earlier cutoff. Thus the hypothesis of \cite[(9.2)]{ringer} fails
at every positive exponent.

We may even prescribe arbitrary finite patterns of selection on
products of large primes. Enumerate all prescriptions on the nonempty
subsets of a finite list of positions, repeating each infinitely often.
After block \(r\), take a fresh ordered list of primes of the required
size \(h\), each greater than the block endpoint and \(2^{r+h}\).
Select exactly the prescribed subset products as singletons, at total
cost at most \(2^{-r}\), and begin the next block above \emph{all}
the products. This meets the pattern requirement in
\cite[Theorem~1]{patterns}. Take multiplier one and \(h=k\).
The middle layer of subsets has size \(\binom k{\lfloor k/2\rfloor}\),
larger for large \(k\) than the required
\(\lceil\exp(\theta(\log k)^{3/2})\rceil\) for any fixed \(\theta>0\).
Extend each requested pattern to all nonempty subsets.
Theorem~\ref{blocks} still gives irrationality. The unrestricted
Erd\H{o}s Problem~257 remains open.

\subsection{Two sampling laws}

Theorem~\ref{digits} uses Ford's estimate for integers having a
divisor in a short interval on a logarithmic scale
\cite[Theorem~1(v)]{ford}. It gives a short proof for ordinary
integers. For Theorem~\ref{blocks} we must also control the position
of the binary digits when divisibility by some primes is forbidden
and other prime probabilities increase. We prove the needed local
estimate in Section~\ref{random}. The final comparison uses the
prime-power shift of Ringer \cite[Appendix~F.11.1]{ringer} in the
record form of \cite[Section~3.2]{mass}. We give the passage to
these shifts in full because large blocks preclude bounding the
contribution by the number of divisors alone.

There are two reasons why the bit length of a weight matters.
First, multiplication by a power of two just moves the place
where a bit is read. Second, to detect a large coefficient
modulo one we must be able to move the observation point far
enough. The main difficulty in Section~\ref{isolate} is to do
this while keeping the other terms small.

\section{Where the nonzero digits lie}

Let \(\Omega(n)\) and \(\omega(n)\) count prime divisors with and
without multiplicity. Subscripts restrict the primes counted.
We number binary places from zero at the units bit. For a positive
integer \(v\) all its ones lie between \(v_2(v)\) and
\(\lfloor\log_2 v\rfloor\), inclusive.

We first locate the bits of a count with a small cutoff.
This will handle either \(D_B(n)\) itself or the count we
subtract from \(\tau(n)\). For the full count a prime occurring once in \(n\)
pairs off the divisors according to whether they contain that
prime. A cutoff can break these pairs. The key will be to find
a large collection of primes whose choices can still be made
freely, all at once. We allow the cutoff to move by a factor
of two because \(n/B\) moves as we sample \(n\).

\begin{lemma}\label{small}
Let \(1\le U\le\sqrt X\) and \(K=\low(n)\). Outside an event of
probability \(O(e^{-ch})\), every positive count of divisors
through a cutoff between \(U\) and \(2U\), with either endpoint
convention at that cutoff, has all its ones in
\([K-Ch,K+Ch]\). Here \(h\ge1\) and the constants are absolute.
\end{lemma}

\begin{proof}
The excess \(E=\Omega(n)-\omega(n)\) has a uniformly bounded
exponential moment. For \(1<a<2\) expand
\(a^E=\sum_{d\mid n}f(d)\), where \(f\) is multiplicative,
\(f(p)=0\) and \(f(p^e)=a^{e-1}-a^{e-2}\) for \(e\ge2\).
Use \(\Prob(d\mid n)\ll1/d\) and \(\sum f(d)/d<\infty\).
For any prime set \(P\), expanding over squarefree divisors gives
\begin{equation}\label{exp}
       \E 2^{\omega_P(n)}\ll\prod_{p\le2X,\ p\in P}(1+1/p).
\end{equation}
We may take \(h\) larger than a fixed absolute constant. If
\(\log U<e^h\), these bounds and Mertens' theorem give
\(\Omega_{\le2U}(n)\ll h\) outside the allowed exception.
This suffices since every count is at most \(2^{\Omega_{\le2U}(n)}\).

Now suppose \(\log U\ge e^h\). How small should the freely
chosen primes be? We can afford to lose \(O(h)\) prime factors.
The reciprocal prime sum from \(Z=U^{e^{-h}}\) to \(U\) is
\(h+O(1)\). The product of the smaller prime powers has expected
logarithm \(O(e^{-h}\log U)\). Choosing \(\Delta=e^{-h/2}\)
therefore makes \(U^\Delta\) large enough to contain this product
with high probability, while keeping the interval we must avoid
near the cutoff short on a logarithmic scale.

Factor
\(n=s b\) using for \(s\) all prime powers at primes at most \(Z\).
The prime factors in \(s\) supply a common power of two to the count
if every eligible divisor of \(b\) can be combined with \emph{every}
divisor of \(s\). Two estimates ensure this.
First, except with probability \(O(e^{-ch})\),
\[
       E\ll h,\qquad \omega_{(Z,2U]}(n)\ll h,\qquad s\le U^\Delta.
\]
For the middle estimate use \eqref{exp} and
\(\sum_{Z<p\le2U}1/p\le h+O(1)\). For the last use
\(\E\log s\ll\sum_{p\le Z}\log p/(p-1)\ll\log Z\) and Markov.

Second, we may discard all integers having any divisor in
\((U^{1-2\Delta},2U]\). In Ford's notation \cite[Theorem~1(v)]{ford}
take \(x=2X,\ y=U^{1-2\Delta},\ z=2U\).
We have \(y\le\sqrt x,\ 2y\le z\le y^2\), and
\(\log(z/y)/\log y\ll\Delta\). The theorem bounds the discarded
proportion by \(O(\Delta^{\delta_F})\) for an absolute
\(\delta_F>0\).

Every remaining count equals \(\tau(s)D_U(b)\). Indeed every
divisor of \(b\) through \(2U\) is at most \(U^{1-2\Delta}\),
even before multiplication by a divisor of \(s\).
The primes occurring exactly once in \(s\) give valuation at least
\(\omega(s)-E\ge K-O(h)\) for the count. Its logarithm to base two
is at most \(\Omega_{\le2U}(n)\le K+O(h)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{digits}]
For \(B\le\sqrt X\), Lemma~\ref{small} with \(U=B\) bounds
both statistics by \(O(h)\), and the number of primes dividing \(n\)
above \(\sqrt X\) is absolutely bounded. Otherwise set \(U=X/B\).
The omitted count
\[
       D'=\tau(n)-D_B(n)=\#\{d:d\mid n,\ d<n/B\}
\]
is positive with cutoff in \((U,2U]\). Its bits are within \(Ch\)
of \(K=\low(n)\), and those of \(\tau(n)\) are within \(Ch\) of
\(J=\omega(n)\), except with probability \(O(e^{-ch})\).
For the latter assertion use
\(J-E\le v_2(\tau(n))\le\log_2\tau(n)\le J+E\).

If the bands overlap, both the span of the difference and \(J-K\)
are \(O(h)\). Otherwise the borrow fills every place strictly
between the two bands with a one. In fact if \(2^l\mid\tau(n)\)
and \(D'<2^l\), the low \(l\) bits of the difference are those of
\(2^l-D'\). Both statistics are therefore \(J-K+O(h)\).
Rescaling \(h\) proves the result.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{normal}]
The expectation follows by summing \(1/p+O(1/X)\) and applying
Mertens' theorem. It suffices to prove the normal limit for \(J_B\).
Here are details of the moment argument, following Granville and
Soundararajan \cite[Proposition~2]{gs}.

Fix \(m\ge1\). Keep only the primes through \(X^{1/(4m)}\), losing
\(O_m(1)\) prime factors and \(O_m(1)\) in the centering. For each
moment through order \(2m\), replace the retained divisibility
indicators by independent Bernoulli variables of means \(1/p\).
Expanding a centered product and counting multiples of its distinct
primes costs \(O_m(1/X)\) per tuple, hence \(O_m(X^{-1/2})\) in
total. In the independent model singleton indices give zero, and
each other distinct index contributes \(O_m(1/p)\). The pairings at
order \(2l\) give \((2l-1)!!\,\mu_B^l+O_m((1+\mu_B)^{l-1})\),
since the variance sum is \(\mu_B+O_m(1)\) and
\(\sum_p p^{-2}<\infty\). All other terms use fewer indices than
half the order and are negligible after normalization. The even
moment bound allows restoration of the discarded primes at order
\(m\) by expansion and H\"older's inequality. The Gaussian moments
determine the law. Finally Theorem~\ref{digits} gives an error
tending to zero in probability on dividing by \(\sqrt{\mu_B}\).
\end{proof}

\section{A local estimate with independent valuations}\label{random}

A one in place \(j-1\) of an integer \(V\) contributes a half to
\(2^{-j}V\) modulo one. Bits above that place disappear, and bits
far below it contribute little. Write \(\|t\|\) for distance to the
nearest integer. We want to sum the expected distances over \(j\),
uniformly in the cutoff, even as the divisibility probabilities vary.

Here a bound on the spread of the bits alone would lose a
factor. Suppose the number of distinct prime factors has
mean \(L\). Its fluctuations put about \(\sqrt{1+L}\) places
within reach. Even an excellent bound outside this range
would leave us summing that many terms of order one. We need
a bound of order \(1/\sqrt{1+L}\) at each of these places.
We will obtain it by estimating the spread of the bits jointly
with the event that the number of primes takes one specified
value.

\begin{lemma}\label{local}
For primes \(p\le B\) take independent nonnegative integer variables
\(v_p\) with
\[
 \Prob(v_p\ge e)=\beta_p p^{1-e}\quad(e\ge1),\qquad
 0\le\beta_p\le\min\left\{\frac34,\frac1p+
                      C_0\frac{(1+\log p)^{1/3}}{p^2}\right\}.
\]
Let \(Z=\prod_{p\le B}p^{v_p}\), \(V=D_B(Z)\) and
\(L=\sum_{p\le B}\beta_p\). Then for \(j\ge1\),
\begin{equation}\label{kernel}
  \E\|2^{-j}V\|\ll \frac1{\sqrt{1+L}}
       \exp\left(-c\min\left\{\frac{(j-L)^2}{1+L},|j-L|\right\}\right).
\end{equation}
Constants depend only on \(C_0\). In particular the sum over \(j\)
is bounded independently of \(B\) and of the probabilities.
\end{lemma}

\begin{proof}
Put \(K=\omega(Z)\), \(E=\Omega(Z)-K\), and
\[
             R=(K-v_2(V))_++(\log_2 V-K)_+ .
\]
We need the width estimate even when \(K\) takes a specified value.
For an atypical count \(n\) we want both a bound on the chance
of exactly \(n\) primes and a penalty for the distance from
the mean. Temporarily raising or lowering the chance
that each prime divides the integer lets us obtain the first bound under a
nearby law. Undoing the change will supply the second.

Tilt the probability by \(e^{\theta K}/\E e^{\theta K}\) for
\(|\theta|\le1/100\), denoting the new law by \(\Prob_\theta\).
The probabilities of a positive exponent become
\(b_p=\beta_p e^\theta/(1+\beta_p(e^\theta-1))\).
They are comparable to \(\beta_p\), bounded away from one and at
most \(1.02/p+O_{C_0}((1+\log p)^{1/3}/p^2)\).
Conditional on a positive exponent, the distribution of the
additional copies of that prime is unchanged.

\subsection*{Keeping the probability of a single value}
The characteristic function of \(K\) at frequency \(t\) in turns
has modulus at most \(\exp(-cL\|t\|^2)\), by multiplying the
Bernoulli factors. Integration gives
\(\sup_n\Prob_\theta(K=n)\ll(1+L)^{-1/2}\). This remains true on
omitting one prime or a set of primes of total \(b_p\)-mass at
most half the total. Also
\[
             \E_\theta[e^{c_1 E}\ind_{K=n}]\ll (1+L)^{-1/2}
\]
for a small absolute \(c_1>0\). Indeed the extra tilt has normalizing
product with factors \(1+O_{C_0}(p^{-2})\), by the geometric lifts,
and retains both comparability and the separation from one.

We claim that uniformly for \(h\ge1\) and all \(n\)
\begin{equation}\label{joint}
       \Prob_\theta(R>4h,\ K=n)\ll (1+L)^{-1/2}e^{-c_2h}.
\end{equation}
The upper deviation of \(\log_2 V\) is at most \(E\).
Suppose first that \(\log B\ge e^h\), and we may again take \(h\)
larger than a constant. Split \(Z=Z_s Z_b\) at \(B^{e^{-h}}\),
with \(Z_s\) the small-prime part. We want to exclude divisors of \(Z_b\)
in a short interval just below \(B\), of relative logarithmic
width \(\delta\). Two demands determine its size. We will
search by choosing a divisor uniformly from a list of at most
\(2^{1.2h}\), after discarding a rare event. A bound proportional
to \(\delta\) for a single choice must survive multiplication
by this list size. Yet \(\delta\) should comfortably exceed
\(e^{-h}\), the scale of \(\log Z_s/\log B\). We take
\(\delta=e^{-0.94h}\) since \(1.2\log 2<0.94<1\).

The mean number of distinct primes in \(Z_b\) is at most
\(1.02h+O_{C_0}(1)\) by Mertens. Thus
\(\Prob_\theta(\Omega(Z_b)>1.2h)\ll e^{-c_3 h}\),
by the exponential moment bound for \(E\) at \(0.1h\) and the
Bernoulli upper tail at \(1.1h\). The latter follows from
\(\prod(1+b_p(e^t-1))\le\exp((e^t-1)\sum b_p)\) with small \(t>0\).
Using the single-value bound after omitting one prime gives
\[
 \E_\theta[\log Z_s\,\ind_{K=n}]
 \ll (1+L)^{-1/2}\sum_{p\le B^{e^{-h}}}\frac{\log p}{p}
 \ll (1+L)^{-1/2}e^{-h}\log B.
\]
Thus \(Z_s>B^\delta\) has the required joint bound.

\subsection*{Ruling out a divisor near the cutoff}
On \(\Omega(Z_b)\le1.2h\), a divisor in \((B^{1-\delta},B]\)
would be found with conditional probability at least \(2^{-1.2h}\)
by choosing a uniform divisor \(W\) of \(Z_b\). Such a hit requires
a prime \(p\ge B^{1/(3h)}\) in \(W\). The probability that any such
prime occurs twice is \(O_{C_0}(B^{-1/(3h)})\), by summing the
second-power probabilities. If its exponent is one, drop the
condition on the number of factors. Exponents of the chosen divisor
are independent across primes. The probability of exponent one is
\(O_{C_0}(1/p)\), and the distribution of the remaining part is that
of an independent copy \(W'\) conditioned to have exponent zero
at \(p\), an event of probability bounded below. Thus the hit
probability with the degree restriction is at most
\[
 O_{C_0}\left(B^{-1/(3h)}+
       \E_\theta\sum_{\substack{p\ge B^{1/(3h)}\\
                    B^{1-\delta}<pW'\le B}}\frac1p\right)
       \ll h(\delta+1/\log B).
\]
At fixed \(W'\) there are \(O(1+\delta\log B)\) dyadic intervals
and each costs \(O(h/\log B)\) by the prime counting upper bound.
Multiplication by \(2^{1.2h}\) still leaves exponential decay.

Both bad events concerning \(Z_b\) alone gain the extra factor
\((1+L)^{-1/2}\) at \(K=n\), after decreasing the exponent if needed.
For \(L>10h+O_{C_0}(1)\) condition on \(Z_b\) and use the single-value
bound on \(Z_s\). Otherwise absorb \(\sqrt{1+L}\) into the exponential.
Off these events and with \(E\le h\) we have
\(V=\tau(Z_s)D_B(Z_b)\) and \(v_2(V)\ge K-1.2h-E\).
This proves \eqref{joint}. If \(\log B< e^h\), then \(L\le h+O_{C_0}(1)\).
The same exponential bounds give \(K\le2h,\ E\le h\) off the
required exception, which suffices.

\subsection*{Putting the center back}
Write \(\Psi_L(u)=\min\{u^2/(1+L),|u|\}\).
Undo the tilt by multiplying the bound at \(K=n\) by at most
\(\exp(L(e^\theta-1)-n\theta)\). Choosing \(\theta\) with the sign
of \(n-L\) and magnitude \(\min(0.01,|n-L|/(4(1+L)))\)
gains the factor \(\exp(-c\Psi_L(n-L))\) in \eqref{joint}
and in the bound for \(K=n\) alone.
When \(R\le |n-j|/2\), the distance is zero for \(j<n\) and
at most \(2^{-|n-j|/2}\) for \(j>n\). The complementary event is
covered by \eqref{joint}, increasing constants at bounded distance.
Sum over \(n\) using the factor \(O(e^{-c'|n-j|})\) just gained.
Since \(\Psi_L\) is 2-Lipschitz, decreasing \(c\) if needed leaves
a convergent geometric sum. This proves \eqref{kernel}. Its sum over
\(j\) is bounded by summing a Gaussian on the central range and an
exponential outside.
\end{proof}

\section{A limiting law on the circle}\label{transfer}

Return to the binary expansion. Two questions have to be
separated. Which blocks contribute to a column? How far is
the column from the binary point? Use \(v\) for the column
and \(j\) for that distance. A shift by \(n\) ties the two
indices together by \(v=n+j\).

Write
\[
 F(v)=\sum_{i\mid v}a_i=\sum_b c_b F_b(v),\qquad
 F_b(v)=\ind_{d_b\mid v}D_{B_b}(v/d_b),
\]
taking the summand to be zero for a nonintegral quotient.
The bound after Theorem~\ref{blocks} and \(F_b(v)\le v\) give
\begin{equation}\label{growth}
        \log\Big(2+\sum_b |c_b| F_b(v)\Big)\ll v^{1/A}.
\end{equation}
Expanding the geometric series and shifting \(n\ge0\) places
therefore gives
\begin{equation}\label{phase}
                  2^n\xi=\sum_{j\ge1}2^{-j}F(n+j)
                         \quad\text{in }\R/\Z .
\end{equation}
Huge integer counts with many trailing binary zeros can contribute
nothing here. This is why we have estimated distance on the circle.

For finitely many blocks and finitely many columns we could
just choose the shift uniformly modulo the least common
multiple of the exponents. We must use one shift for all the
tests. For example, its residues modulo 4 and 6 must have the
same parity. The following construction makes compatible choices
for all finite lists at once.

Choose a random profinite integer \(z\), that is, independent
uniform base-\(p\) digits for every prime \(p\), with ordinary
carries on addition. Its law is Haar probability, uniform modulo
every integer. The finitely many divisibility tests for a block
define \(F_b(z)\) as well. Since \(\sum_b 1/d_b<\infty\), almost
surely only finitely many blocks are active at each offset \(z+j\).
Define \(F\) there by the block sum.

\begin{lemma}\label{haar}
The logarithmic orbit measures in Theorem~\ref{blocks} converge
to the law \(\mu\) of
\[
               \Phi(z)=\sum_{j\ge1}2^{-j}F(z+j)\pmod1 .
\]
The series converges absolutely in circle distance almost surely.
\end{lemma}
\begin{proof}
Put \(z_Y=\prod_{p\le Y}p^{v_p(z)}\).
Conditional on \(d_b\mid z_Y\), when possible, the quotient
has the original valuation law by geometric lifting.
Primes above \(Y\) are absent.
Lemma~\ref{local} and the activation probability at most \(1/d_b\)
give
\begin{equation}\label{costphase}
       \sum_{j\ge1}\E\|2^{-j}c_b F_b(z_Y)\|\ll K_b/d_b .
\end{equation}
Indeed for weight one sum \eqref{kernel}. Expand \(|c_b|\) in
binary. A bit at place \(t\) contributes nothing for \(j\le t\)
and shifts the same sum by \(t\) for \(j>t\). The same estimate
holds for \(z\) without a cutoff. Translation invariance lets us
replace \(z\) there by \(z+j\) at each offset. Summing the bounds
over blocks proves the asserted convergence.

Now draw \(1\le n\le X\) with probability \(1/(nH_X)\).
Any finite list of blocks observed at finitely many offsets is
periodic. Its law tends to the Haar law for these observations
by summing reciprocals on each residue class.

Periodicity alone gives no uniform estimate for the omitted
blocks. Their periods can exceed the entire sample. This is
where the weights \(1/n\) help. Independent geometric prime
exponents give, for \(v\le 2X\),
\[
 \Prob(z_{2X}=v)=\frac1v\prod_{p\le2X}(1-1/p)
                       \asymp\frac1{vH_X}
\]
by Mertens' theorem. For \(j\le n\) the column \(v=n+j\)
lies between \(n\) and \(2n\). Thus the probability assigned
to \(n\) in our sample is at most a constant times the model
probability of column \(n+j\). Summing first over \(n\) for
each \(j\), then over \(j\), we can use \eqref{costphase}
with the same \(Y=2X\) for all omitted blocks.

For \(n<j\le J\) the affected choices of \(n\) have vanishing
probability at fixed \(J\). For \(j>J,\ n<j\), use
\eqref{growth} at \(v=n+j<2j\) for the entire sum. The resulting
bound \(\sum_{j>J}2^{-j}\exp(O(j^{1/A}))\) tends to zero.
For a fixed finite list its tail is small also when \(n\ge j\),
since \(F_b\le B_b\). Testing a Lipschitz function, we can thus
choose first a large finite list, then the window \(J\), and
finally take \(X\to\infty\). This gives weak convergence.
\end{proof}

\section{Prescribing the prime coordinates}\label{coords}

We next show that certain deterministic values belong to the
support of \(\mu\). If \(\xi\) were rational with denominator
\(Q\), this support would lie in \(\frac1Q\Z/\Z\) by
Lemma~\ref{haar}. Producing two supported values that violate
this restriction will prove irrationality.

First imagine trying to put \(\xi\) itself in the support.
We would like the shifted argument \(z+j\) to have exactly
the prime powers of \(j\) for the first few \(j\). Specifying
finitely many residues can ensure the correct powers at small
primes. It cannot prevent a new, very large prime factor.
We will exclude more and more of those primes, keeping the
number of target columns fixed until the first limit is taken.

Later we will want to change one column in a controlled way.
We therefore allow a prescribed shift at each of finitely many
primes. For example, suppose we add 2 when testing divisibility
by powers of 2, and make no change at the odd primes. At offset
6 we take the power of 2 from \(6+2=8\) and the odd part
from \(6\). Their product is \(8\cdot3=24\), so we now read
\(F(24)\) in place of \(F(6)\). The same shift must work for
all columns at once.

Choose a finite prime set \(S\). At each \(p\in S\) choose a
\(p\)-adic integer \(r_p\), meaning a compatible sequence of
residues modulo \(p,p^2,\ldots\), such that \(j+r_p\ne0\)
for every positive integer \(j\). Set \(r_p=0\) elsewhere.
Define
\[
                     m_j=\prod_p p^{v_p(j+r_p)} .
\]
Only primes in \(S\) or dividing \(j\) contribute. We allow
infinite digit strings so that we can choose later digits of
these shifts at random in Section~\ref{isolate}.

\begin{proposition}\label{support}
Suppose that for some \(3<D<A\),
\begin{equation}\label{budget}
                  \sum_{j\le M}m_j\ll_r M^D\qquad(M\ge1),
\end{equation}
with a constant allowed to depend on the chosen shifts. Then
\begin{equation}\label{shifted}
              \sum_{j\ge1}2^{-j}F(m_j)\pmod1\ \in\supp\mu .
\end{equation}
In particular \(\xi\bmod1\in\supp\mu\), by taking all shifts zero.
\end{proposition}
\begin{proof}
The deterministic series converges absolutely since
\(\log(2+|F(m_j)|)\ll_r j^{D/A}=o(j)\).

Two cutoffs serve different purposes. We want agreement at the
first \(H\) offsets. Congruences at small primes prescribe the
desired exponents there. We also need to prevent \emph{every}
larger prime from dividing these \(H\) arguments. We exclude
them through a second cutoff \(s\), then send \(s\) to infinity
with \(H\) fixed. Only afterwards can we increase \(H\). Each
limit requires its own bound on the remaining offsets.

Fix \(H\ge1\). Choose \(P_0>4H\) exceeding both the primes of \(S\)
and a sufficiently large absolute constant, with
\(P_0=O_S(H+1)\). For \(p\le P_0\) impose
\(z\equiv r_p\bmod p^{l_p}\) with \(l_p>\max_{1\le j\le H} v_p(j+r_p)\).
Only finite congruences are imposed, even for shifts with infinitely many digits.
At each larger prime we must at least protect the first \(H\)
offsets. We protect a few extra offsets when the prime is
very large. In the limiting law this leaves each argument at
offset \(j\) only primes below a bound depending on \(j\) and
\(P_0\). The cube root below makes the logarithm of that bound
grow only cubically in \(j\).

For \(P_0<p\le s\) forbid
\[
       z\equiv-1,\ldots,-J(p)\pmod p,\qquad
       J(p)=\max(H,\lfloor(\log p)^{1/3}\rfloor)<p/2.
\]
For every finite \(s>P_0\) these conditions have positive probability
and therefore keep \(\Phi(z)\) in \(\supp\mu\) almost surely.
We first hold \(H,P_0\) and the precisions fixed.

\subsection{Controlling the tail uniformly in the last prime}

In this first limit we can drop the conditions through \(P_0\)
for upper bounds. Restoring them costs a factor depending on
\(H\) and the fixed precisions, independent of \(s\).
Write \(\Prob_s\) for the law with just the exclusions at
\(P_0<p\le s\).

These exclusions create a new problem. If divisibility of
\(z+j\) by such a prime is still possible, its probability
has risen from \(1/p\) to \(1/(p-J(p))\). The factors
\(p/(p-J(p))\) can accumulate over the primes in a block step.
For small primes we will recover the lost factor by averaging
over \(j\) through short periods. For large primes we will
discard offsets where the product becomes too large.

In a large dyadic interval \(M\le j<2M\) put \(P=c_0\log M\)
with \(c_0\) so small that \(\prod_{p\le P}p\le M^{1/4}\).
Since \(-\log(1-x)\le2x\) for \(0\le x\le1/2\), twice the
following sum bounds the logarithm of the product over the
restricted primes above \(P\) that divide \(z+j\).
\[
           W_j=\sum_{P<p\le s,\ p>P_0}\frac{J(p)}p\,\ind_{p\mid z+j}.
\]
Uniformly in \(s,j\), \(\Prob_s(W_j>5)\ll_H M^{-4}\).
Indeed each first divisibility probability is at most \(2/p\).
For \(v=\log M\), independence gives
\[
 \log\E_s e^{vW_j}\le\sum_{p>P}\frac2p(e^{vJ(p)/p}-1)
 \ll v\,e^{O((\log P)^{1/3})}
                   \sum_{l>P}\frac{(\log l)^{1/3}}{l^2}=o(v)
\]
once \(P\) is large in terms of \(H\). Apply Markov's inequality.
At the finitely many smaller offsets set \(W_j=0\).

For each block write \(d=d_b,B=B_b,K=K_b\). We claim that
\begin{equation}\label{conditioned}
 \sum_{j\ge1}\E_s\left[\ind_{W_j\le5}\|2^{-j}c_b F_b(z+j)\|\right]
                             \ll_{H,P_0}K/d .
\end{equation}
There are two ranges. Through \(2K\) we can charge the whole
weight once whenever \(d\mid z+j\). Later we charge its bits
separately. This avoids paying \(K\) times for every early offset.

\subsubsection*{The probability of activation}
On a large dyad split \(d=d_1d_2\) at the primes through \(P\).
If the primes of \(d_2\) alone force \(W_j>5\), the summand is
zero. Otherwise
\[
       \Prob_s(d\mid z+j)\le e^{10}d_2^{-1}\Prob_s(d_1\mid z+j),
\]
since \(p/(p-J(p))\le\exp(2J(p)/p)\) at the restricted high primes.
The last probability is periodic in \(j\) with period dividing
\(\prod_{p\le P}p\), and mean \(1/d_1\). Indeed for a restricted
\(p^e\parallel d_1\) the local probability is \(p^{1-e}/(p-J(p))\)
on exactly \(p-J(p)\) classes modulo \(p\), since higher digits
are uniform. At the other primes it is \(p^{-e}\). Apply the
Chinese remainder theorem.

The period is at most \(M^{1/4}\), so the sum of the activation
bounds over the dyad is \(O(M/d)\). For the finitely many smaller
offsets only finitely many primes can increase the probability,
since a restricted prime allowing divisibility has \(J(p)<j\).
Thus all \(j\le2K\) together cost \(O_{H,P_0}(K/d)\).

\subsubsection*{Reading one bit of the weight}
Fix a bit at place \(t<K\) and take \(j>2K\). Its distance
uses the exponent \(i=j-t\), so \(j/2<i\le j\). The prime
probabilities still depend on the original offset \(j\).
Condition only on \(d\mid z+j\) whenever possible, dropping the
\(W_j\) restriction after using the preceding activation bound.
For primes dividing \(d\) the quotient has ordinary geometric
valuations. Elsewhere the first probabilities are \(1/p\), zero,
or \(1/(p-J(p))\), with ordinary lifts. These satisfy
Lemma~\ref{local} with constants depending on \(H\). Its
parameter \(L\) lies between
\[
 L_*=\sum_{s<p\le B}1/p
     \quad\text{and}\quad L_*+O_{P_0,H}(\log(2+i)),
\]
since a restricted prime allowing divisibility must be below
\(\exp((j+1)^3)\), including when it divides \(d\).
Use Mertens' theorem and \(j<2i\). The conditional expected
distance is at most
\[
 \frac{C}{\sqrt{1+L_*}}\exp(-c\Psi_{L_*}(i-L_*)).
\]
Indeed put \(a=1+L_*\). For \(i\le2a\) the displacement is
\(O(\sqrt a)\) and \(1+L\asymp a\), so
\(\Psi_L(i-L)\ge c'(i-L_*)^2/a-O(1)\).
For \(i>2a\) the displacement is \(o(i)\), giving an exponent
of order \(i\) outside a bounded range.

Divide a dyad of \(j\)'s into intervals of length
\(\lceil\sqrt M\rceil\). Over a partial interval enlarge it to
this length only for the periodic sum. That sum is at most twice
the length divided by \(d_1\). On dyads \(a/4\le M\le4a\),
length times the kernel supremum over each original interval
sums to \(O(1)\) by a Gaussian series about \(j=t+L_*\).
Indeed \(i\le8a\) there and the interval length is comparable
to \(\sqrt a\). On the other dyads \(M/2<i<2M\) gives a total
\(O(M e^{-c''(M+a)})\) before the factor \(1/d\).
Thus each bit costs \(O_{H,P_0}(1/d)\). Summing over bits proves
\eqref{conditioned}.

Consequently the circle tail past a growing offset tends to zero
in probability uniformly in \(s\). Discard the union of the events
\(W_j>5\) in that tail once, before summing over blocks. Apply
\eqref{conditioned} and \eqref{cost} to all but a finite list,
and \(|c_b F_b|\le |c_b|B_b\) to the list. We may now restore the initial
conditions.

\subsection{After excluding all the large primes}

Let \(s\to\infty\) at fixed \(H\). Write \(N_j\) for the limiting
argument at offset \(j\), the product of all its exact prime powers.
It is an ordinary integer almost surely. Indeed only primes through
\[
                 Y_j=\max(P_0,\exp((j+1)^3))
\]
can occur. The prime coordinates are independent, with the stated
congruences through \(P_0\) and exclusions at every larger prime.
All offsets use the same coordinates. The joint law of any finite
list of blocks in a fixed window stabilizes, since it uses finitely
many residue tests. For each fixed \(j\) the probability that block
\(b\) contributes is \(O_{j,H,P_0}(1/d_b)\) uniformly in \(s\),
since only primes through \(Y_j\) can increase that probability.
We can therefore remove the finite list restriction by \eqref{cost}.
The uniform circle tail proved above now gives
\[
                 \sum_{j\ge1}2^{-j}F(N_j)\pmod1\ \in\supp\mu
                            \quad\text{almost surely}.
\]
Indeed the tail probability bounds pass first to finite stretches
in the limit law and then to the sum of distances by monotonicity.
The series therefore converges absolutely in circle distance
almost surely. Truncating the series shows convergence in law
from the finite restrictions, which suffices since the support
is closed.

\subsection{Letting the number of prescribed offsets grow}

Through \(H\) we have \(N_j=m_j\). For \(j>H\) we must bound the
circle tail uniformly in \(H\), including the effect of every
prescribed digit. Fix \(\epsilon>0\) with \(D+\epsilon<A\), and put
\[
 W'_j=\sum_{P_0<p\le Y_j}\frac{J(p)}p\,\ind_{p\mid N_j},
 \qquad E_j=\{W'_j\le(\epsilon/2)\log(1+j)\}.
\]
Each first probability in the sum is at most \(2/p\). For every
fixed \(v>0\), independence and \(J(p)/p<1/2\) give
\[
      \log\E e^{vW'_j}\ll_v
         \sum_{p>P_0}\frac{H+(\log p)^{1/3}}{p^2}\ll_v1 .
\]
Take \(v>4/\epsilon\). The probability of any \(E_j\) failing
for \(j>H\) tends to zero. We discard this union once for all
blocks.

For every integer \(u\ge1\) we claim
\begin{equation}\label{inflation}
              \Prob(E_j,\ u\mid N_j)\le m_j(1+j)^\epsilon/u .
\end{equation}
Here the comma denotes intersection. At \(p\le P_0\) the initial
congruence increases the probability of \(p^e\mid N_j\) over
\(p^{-e}\) by a factor at most \(p^{v_p(j+r_p)}\). Indeed the
valuation is fixed up to precision \(l_p\) and any lifts beyond
it remain uniform. At each larger prime dividing \(u\) the
increase is at most \(e^{2J(p)/p}\) if the event is possible.
These primes already force their contributions to \(W'_j\).
If their sum exceeds the threshold the intersection is empty.
Otherwise we can drop \(E_j\) and bound the product of these
factors by \((1+j)^\epsilon\), proving \eqref{inflation}.

We now need a bound independent of \(H\). Early columns can
have very large weights, but on the circle an active block can
cost at most a half. Late columns have an advantage of their
own, the factor \(2^{-j}\). We therefore use the divisibility
bound twice, once counting whether a block occurs and once
counting how many of its terms occur.

Apply \eqref{inflation} first to \(d_b\), counting activation only.
Next apply it to every \(d_b h\) with \(h\le B_b\). Indeed
\(F_b(N_j)\) counts exactly these divisibilities. Even when \(h\)
and \(d_b\) share a prime, \eqref{inflation} uses the entire product.
Only \(h\) with all primes at most \(Y_j\) can occur, and
\[
 \sum_{h:\ p\mid h\Rightarrow p\le Y_j}\frac1h
       =\prod_{p\le Y_j}(1-1/p)^{-1}\ll_S(1+j)^3 .
\]
Taking the better estimate yields
\[
  \E[\ind_{E_j}\|2^{-j}c_b F_b(N_j)\|]
    \ll_S\frac{m_j(1+j)^\epsilon}{d_b}
                         \min\{1,2^{K_b-j}(1+j)^3\}.
\]
Through \(2K_b\) use only the first alternative. Equation
\eqref{budget} bounds the sum by \(O_r(K_b^{D+\epsilon}/d_b)\).
Beyond \(2K_b\), use \(2^{K_b-j}\le2^{-j/2}\) and
\(m_j\ll_r j^D\) to get \(O_r(1/d_b)\).
Thus the majorant, independent of \(H\), is summable over all
blocks and offsets by \eqref{cost}. Its tail tends to zero.
This proves convergence in probability on the circle to the
deterministic value in \eqref{shifted}. Closedness of the
support proves the proposition.
\end{proof}

\section{Isolating one coefficient}\label{isolate}

Suppose \(\xi\) is rational with denominator \(Q\). By
Proposition~\ref{support}, for every allowed choice of shifts,
\[
                         Q\sum_{j\ge1}2^{-j}F(m_j)\in\Z .
\]
We want two choices that make the difference of these integers
close to a number of magnitude between \(1/4\) and \(1/2\).

Why compare two versions of the same column? For example,
\[
             F(12)-F(6)
               =(a_1+a_2+a_3+a_4+a_6+a_{12})
                    -(a_1+a_2+a_3+a_6)=a_4+a_{12}.
\]
Dividing 12 by 2 has removed precisely the divisors containing
the full power \(2^2\). If 12 is the first multiple of 4 with
a nonzero coefficient, the difference isolates \(a_{12}\).
We can repeat this whenever a prime power divides a surviving
index for the first time.

Read the support of \(a_i\) in increasing order. Take \(d\) at
which the largest exact prime power \(L=p^\alpha\) sets a strict
record. These records are unbounded, since integers all of whose
prime powers are at most \(L\) divide \(\lcm(1,\ldots,L)\).
Every divisor of \(d\) missing from \(d/p\) is divisible by \(L\).
No support index below \(d\) is such a multiple, so
\[
                             F(d)-F(d/p)=a_d .
\]
At offset \(J\) the contribution to the difference of the
two putative integers would be \(Q2^{-J}a_d\). For small
\(J\) this might itself be an integer. For large \(J\) it
might be too small to distinguish from the remaining terms.
We keep its magnitude between a quarter and a half.

Choose \(J\) so \(2Q|a_d|<2^J\le4Q|a_d|\). The growth bound
gives \(J\ll d^{1/A}\), potentially much larger than \(L\).
We arrange \(m_J=d,\ m'_J=d/p\). The prime-power comparison
of \cite[Appendix~F.11.1]{ringer} and \cite[Section~3.2]{mass}
keeps nearby terms equal. To reach this moving offset we also
need small arguments \emph{away} from it.

\subsection{Choosing the unused digits of the shifts}

Fix \(3<D<A\). We will arrange that for every \(M\ge1\),
\begin{equation}\label{off}
      \sum_{\substack{j\le M\\j\ne J}}(m_j+m'_j)
                           \ll_D \max(M,J)^D .
\end{equation}
The constant here is independent of the record. Restoring the
center will give \eqref{budget} separately for each fixed choice,
where dependence on that choice is allowed.

At each prime \(q\) we vary, fixing \(m_J\) prescribes the
number of initial zeros in the base-\(q\) expansion of
\(J+r_q\), read from the units digit upwards.
Once the first nonzero digit appears, all later digits are free.
A poor choice of the remaining digits could make a different
column divisible by a huge prime power. We randomize the free digits to show that a choice exists
which controls the sum of the other arguments on every scale.
Including the primes of \(J\) lets us remove the factors of the
original offset that do not belong to \(d\).

Take \(S\) to be the primes dividing \(dJ\). Independently at
each \(q\in S\), let
\[
                 J+r_q=q^{e_q}U_q,\qquad e_q=v_q(d),
\]
where \(U_q\) is a uniform \(q\)-adic unit. Its first digit is
uniform among the nonzero digits and all later digits are
independent and uniform. For the second vector keep all shifts
except at \(p\), where we take
\[
                   J+r'_p=p^{\alpha-1}U'_p .
\]
Use a fresh unit conditioned to have first digit in
\([p/4,3p/4]\), an event of probability at least \(1/4\) even at
the small primes. This puts the second residue at distance at
least \(L/4\) from zero modulo \(L\).
The exponents at the center are now as prescribed, including zero
at primes dividing \(J\) alone. With probability one none of the
countably many shifted coordinates vanishes.

For \(j\ne J\) put \(k=j-J\), and fix \(0<t<1\).
At a prime \(q\in S\) let \(e\) be its prescribed exponent in
either vector and \(f=v_q(k)\). If \(e\ne f\) the valuation of
\(k+q^e U\) is \(\min(e,f)\). For \(e=f\) the excess \(G\)
over \(e\) satisfies
\[
               \Prob(G\ge a)\le\frac4{(q-1)q^{a-1}}\quad(a\ge1),
\]
since just one unit class modulo \(q^a\) can give the extra
divisibility. Summing the tail after multiplying by
\(q^{ta}-q^{t(a-1)}\) gives
\[
    \E q^{t v_q(k+q^e U)}
         \le q^{tf}(1+\ind_{e=f}C_t q^{t-1}).
\]
The factors \(q^{tf}\) multiply to at most \(|k|^t\). Outside
\(S\) the factors contribute at most \(j^t\). For \(e=f>0\)
the prime divides \(k\), and for \(e=f=0\) it divides \(J\)
with the possible exception of \(p\). For any \(\eta>0\),
\[
 (1+C_t)\prod_{q\mid J|k|}(1+C_t q^{t-1})
                  \ll_{t,\eta}(J|k|)^{\eta/2}
\]
by comparing each large factor with \(q^{\eta/2}\).
Independence across primes now gives
\(\E[m_j^t+(m'_j)^t]\ll_{t,\eta}(j+J)^{2t+\eta}\).

This explains the threshold in our proof. Two factors of scale
\(M\) come from \(j\) and \(|k|\), and we sum over \(M\)
positions. Since \(D>3\), we can choose \(t\) close enough to
one and \(\eta>0\) small enough that \(Dt>1+2t+\eta\).
For \(M\ge J\), subadditivity bounds the \(t\)-th moment of the
sum in \eqref{off} by \(O_{t,\eta}(M^{1+2t+\eta})\).
No independence across offsets is needed. By Markov's inequality
the probability that this sum ever exceeds \(C_*M^D\) at dyadic
\(M\ge J\) is
\[
          \ll_{t,\eta} C_*^{-t}\sum_{a\ge0}2^{a(1+2t+\eta-Dt)} .
\]
Choose \(C_*\) large enough in terms of \(D\) to make this less
than one. Fix a successful pair of shifts. Rounding
\(\max(M,J)\) up to a power of two proves \eqref{off}.

\subsection{Why the earlier terms cancel}

Use Proposition~\ref{support} for each fixed pair before taking
the records to infinity. At every offset the \(p\)-coordinates
agree modulo \(p^{\alpha-1}\), and the others agree exactly.
For \(j\ne J\) below \(\max(L/8,J)\) there are two cases.

If \(J\le L/8\), the displacement has magnitude less than
\(L/8\). Both shifted coordinates at \(p\) avoid zero modulo
\(L\). Their valuations therefore agree and \(m_j=m'_j\).

If \(J>L/8\), these earlier offsets satisfy \(j<J\).
By \eqref{off} both arguments are \(O_D(J^D)=O(d^{D/A})<d\)
for large records. Every divisor of only one of them is divisible
by \(L\), so its coefficient vanishes by the record property.
Thus \(F(m_j)=F(m'_j)\) even when the arguments differ.

For \(j\ge\max(L/8,J)\), \(j\ne J\), both arguments are
\(O_D(j^D)\). By \eqref{growth} their divisor sums are at most
\(\exp(O(j^{D/A}))\) in magnitude, uniformly in the record.
Since \(D/A<1\), the entire weighted difference off the center
tends to zero. The two integers therefore differ by
\(Q2^{-J}a_d+o(1)\), impossible since the leading term has
magnitude in \([1/4,1/2)\). This proves irrationality.

\section{Which words recur?}

\begin{proof}[Completion of Theorem~\ref{blocks}]
Weak convergence alone permits a word in the initial digits
to disappear forever. What rules that out here is the zero-shift
case of Proposition~\ref{support}. It puts the starting point
itself in the support, even though the empirical measures begin
one step later.

We follow the orbit argument of \cite[Section~5]{freq}. Almost surely \(F(z+1)\) is an integer, so
\(\Phi(z+1)=2\Phi(z)\) on the circle. Translation by one on the
profinite integers is ergodic. Indeed the conditional averages
of an invariant indicator on each finite quotient are constant
by transitivity, and the quotients modulo factorials generate
the full sigma field. Thus doubling preserves \(\mu\) and is
ergodic for it.

By Proposition~\ref{support}, \(\xi\bmod1\) belongs to
\(\supp\mu\). Invariance and continuity put the whole forward
orbit there. Conversely the logarithmic averages are supported
on the orbit closure, proving equality. Any atom would give a
finite forward orbit because masses cannot decrease under
doubling. The resulting cycle has positive mass and is invariant
up to a null set, hence has full mass. Its points are rational,
contradicting irrationality of \(\xi\) in the support.

Why should the limiting distribution be singular? A finite
list of blocks over a finite window repeats exactly after a
common period. The infinite sum still remembers these periods
in the following sense.

A finite list of blocks at finitely many offsets depends only on
a residue class. Its value is unchanged by adding \(k!\) for
all sufficiently large \(k\). These approximations converge to
\(\Phi\) in mean circle distance by Lemma~\ref{haar} and its
proof. Translation preserves the input law, so
\[
 \int e^{2\pi i(2^{k!}-1)y}\,d\mu(y)
   =\E e^{2\pi i(\Phi(z+k!)-\Phi(z))}\longrightarrow1.
\]
The absolutely continuous part contributes \(o(1)\) by the
Riemann--Lebesgue lemma. The remaining mass must be one.

We can now return to the binary digits. For instance the
word \(01\) starts the fractional part exactly on
\([1/4,1/2)\). A word of length \(l\) specifies a half-open dyadic interval of
length \(2^{-l}\). Its endpoints have zero mass, so the logarithmic
frequency exists and equals its measure. Every occurrence puts an
orbit point in the interior by irrationality, giving positive
measure by the support identity. Since dyadic intervals determine
a probability law and \(\mu\) is singular, these frequencies cannot
all equal the interval lengths. Ordinary normality would imply
the uniform logarithmic frequencies by summation by parts.
\end{proof}

\newpage
\section{Verification}
From the project or extracted archive run \texttt{python3 checks/check.py}.
The program checks the worked examples in Sections~1, 5 and 6.
It tests binary borrowing, complementary counts, paired
valuations at finite offsets, binary weight shifts and the local
unit-class bound. These calculations do not verify the limiting
arguments.

A separate AI reviewer checked the mathematics and exposition of
the eight- and ten-page drafts of 2 January 2027, then examined
the revised Theorem~\ref{blocks} and Sections~4--7 of the
twelve-page draft. The reviewer also proposed the logarithmic
cost and orbit argument. The examples and proof explanations
were revised after review. No formal verification has been
performed.

\end{document}